\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[left=25mm,right=25mm,top=24mm,bottom=24mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{184961}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Atsuo Sadahiro},pdftitle={Reflection of attainable maxima about a Fibonacci number}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\ph}{\varphi}

\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Reflection of attainable maxima\\[3pt] about a Fibonacci number\par}
\medskip
{\large Primitive sets with additive relations and no doublings}\\[10pt]
Atsuo Sadahiro\\[2pt]
{\small\href{https://orcid.org/0009-0007-0245-0426}{ORCID 0009-0007-0245-0426} $\cdot$ Version 2 $\cdot$ 29 December 2026}
\end{center}
\begin{abstract}
Consider $t+1$ distinct positive integers with greatest common divisor one and no pair $x,2x$. Suppose their internal sum relations determine them up to scale. We give a computer-assisted argument that, for $t\ge10$, the attainable maxima in $[F_{t+1}-F_{t-6},F_{t+1}+F_{t-6}]$ are symmetric about $F_{t+1}$. Their distances from the center are exactly $F_{t-s}$ for $6\le s\le t$ and $s\equiv0,4\pmod6$. Each maximum in this interval determines its set. Reflection changes just the first sum adjoined to a common seed. Below the center, a single determinant threshold suffices from order ten onward. Projection onto a two-dimensional kernel then rules out competing uses of a summand.
\end{abstract}

\section{A reflection rule}
Let $F_0=0$, $F_1=1$, $F_{j+2}=F_{j+1}+F_j$, and put
\[
 H_t=F_{t+1},\qquad T_t=H_t-F_{t-6},\qquad L_t=H_t+F_{t-6}.
\]
An \emph{admissible set of order $t$} is a set $V$ of $t+1$ positive integers with $\gcd V=1$, no pair $x,2x$, and rank $t$ over $\mathbb Q$ for the rows $e_a+e_b-e_c$ with $a+b=c$ in $V$. The kernel is spanned by the value vector. Count unordered representations. Write $P$ for adjoining the sum of the largest two values and $Q$ for adjoining the sum of the largest and third largest. Define
\[
 I_t=\{s:6\le s\le t,\ s\equiv0,4\pmod6\},\qquad
 A_s=\{F_{s+1}\}\cup\{|F_{s+1-j}+(-1)^{j+1}F_j|:1\le j\le s\}.
\]

\begin{thm}\label{main}
For $t\ge10$ the following table lists all admissible sets with maximum at least $T_t$. Each listed maximum occurs once.
\begin{center}
\begin{tabular}{lll}
\toprule
Index & Set & Maximum\\\midrule
$s\in I_t,\ s<t$ & $P^{t-s}(A_s)$ & $H_t+F_{t-s}$\\
$s\in I_t,\ s<t$ & $P^{t-s-1}Q(A_s)$ & $H_t-F_{t-s}$\\
$t\in I_t$ & $A_t$ & $H_t$\\\bottomrule
\end{tabular}
\end{center}
For $7\le t\le9$ the same list applies with two additional sets, both attaining $T_t$,
\[
 \{2,3,5,7,8,9,11,20\}\quad(t=7),\qquad
 \{1,4,5,6,7,9,13,22,31,53\}\quad(t=9).
\]
\end{thm}
At order 17 the pairs are $(2495,2673)$, $(2571,2597)$, $(2579,2589)$ and $(2583,2585)$. Their common midpoint 2584 is absent. The number of sets in the window for $t\ge10$ is $2|I_t|-\mathbf1_{t\in I_t}$. Replacing the first extension by its partner gives an involution fixing precisely the center set when it exists.

The upper half was proved in \cite[Theorem 1]{P4}. Here we deduce both halves together, using from that paper only the seed lemma and its ordering of the groups. We use the extremal bound $L_t$ and its unique standard example $P^{t-6}(A_6)$ from \cite{P2}, and the second maximum and multiple-representation lemma from \cite{P3}. The new lower threshold gives the reflection rule. We use the corrected second versions of these papers and give a single-deletion proof of connectivity in Section~\ref{cost}.

\paragraph{Construction.}
The largest three values of $A_s$ are $F_{s+1},F_s+1,F_s-1$ by \cite{P4}. Half the sum defining $Q$ lies strictly between the first two since $F_{s-1}>3$. For $P$ this holds on every admissible set. These extensions preserve the gcd and add one independent row. When present, the first two offsets from the corresponding centers are both $+1$ or both $-1$. Thereafter they add. Distinct positive indices $t-s$ differ by at least two, so the repeated Fibonacci value 1 creates no ambiguity.

\section{Reduction to a predecessor}
\begin{prop}\label{pred}
Let $t\ge10$ and let $M>N$ be the largest elements of an admissible set of order $t-1$. If $M$ has two representations and $M+N\ge T_t$, the set is $A_{t-1}$, with $t-1\in I_{t-1}$.
\end{prop}

\begin{proof}[Proof of Theorem~\ref{main} given Proposition~\ref{pred}]
Write $\ph=(1+\sqrt5)/2$. We have $T_t^2>0.48786\ph^{2t}$ for $t\ge10$ by checking 10 and 11 and adding the unsquared inequalities. Consider any maximum $m\ge T_t$ at order $t\ge10$. If it has two representations, then $m>5^{-1/4}\ph^t$. By the multiple-representation lemma of \cite{P3}, $t$ is even and the other values are those in the formula for $A_t$, since reflection $j\mapsto t+1-j$ identifies the two signs after taking absolute values. Moreover $m=H_t$ by the exhaustive path argument of that lemma. The seed lemma of \cite{P4} gives $t\in I_t$. This settles the case without invoking the upper classification. Otherwise the maximum occurs in exactly one sum row by full rank and positivity. Deleting it preserves admissibility since its value is recovered by addition. For orders 7, 8 and 9 the second values in Section 3 of \cite{P3} are $20,33,53$, with multiplicities $2,1,2$. They equal $T_t$ and lie below $H_t$. The listed sets exhaust these counts by construction and the two exceptional examples, whose admissibility is also checked in Section~\ref{finite}. The first value is unique by \cite{P2}.

Call a set classified if it belongs to the table or the two exceptions. For a classified set of order $n\ge8$ obtained by extension, the third value is at most $L_{n-2}$. After just one extension it is $F_{n-1}+1$, and otherwise it is the maximum two steps earlier. The order-nine exception has third value $22=L_7$. For a one-step extension in this range the seed order is at least ten, so $F_{n-1}+1\le L_{n-2}$. For a seed of order $n\ge10$ the fourth value is at most $F_{n-1}+1$ by the seed formula in \cite{P4}. The sum of its second and third is $2F_n$. This is smaller than $H_n+F_{n-1}$ since $2F_{n-1}>F_n$, and $F_{n-1}+1\le L_{n-2}$. Thus any new maximum except $P$, or $Q$ on a seed, is at most $L_n+L_{n-2}$. For $t\ge10$,
\[
 L_{t-1}+L_{t-3}<T_t,\qquad 2L_{t-2}+L_{t-4}<T_t.
\]
The left sides start at $79,127$ and $83,136$ for $t=10,11$, against $86,139$. All three sequences add. The two exceptional sets can never return to the window after a positive number $k$ of extensions. Their top pairs are $(20,11)$ and $(53,31)$, each two short in the second coordinate relative to the lower construction. Coordinatewise maximization by $P$ leaves a deficit $2F_k$ from the lower endpoint.

Proceed by induction for a uniquely represented maximum, writing $M>N$ for the top two remaining values. Then $M+N\ge m\ge T_t$. A classified predecessor now gives only the stated constructions. Otherwise its maximum $M$ is below $T_{t-1}$ and, by Proposition~\ref{pred}, uniquely represented. Delete it too. If the resulting set is classified, then $N\le L_{t-2}$. A disallowed extension to $M$ would give $M\le L_{t-2}+L_{t-4}$ and hence $M+N<T_t$ by the second inequality. An allowed extension from an exceptional set cannot reach the window even with one further extension, as just shown. Every other allowed extension gives a classified predecessor. At $n=8$ both listed extensions have third value $13=L_6$, so this includes $t=10$. If both predecessors are unclassified, $M+N<T_{t-1}+T_{t-2}=T_t$, impossible.
\end{proof}

\section{Connected determinants at the lower threshold}\label{cost}
Take a basis of additive rows including the two representations of $M$, and adjoin $S=e_M+e_N$. We use a label for its unit vector when writing rows. The absolute determinant is a positive multiple of $M+N$ by primitive maximal minors. Every column occurs at least twice in the additive basis. A missing column contradicts the positive one-dimensional kernel. A single occurrence permits deletion and recovery by a sum or difference, giving $M+N<2L_{t-2}<T_t$. The two representations ensure that $M$ remains.

Join rows having nonzero inner product, called a contact. For $k$ rows write $h_k$ for their Gram determinant and call $h_k/\ph^{2k}$ their cost. Set
\[
 c=0.48786,\qquad T_t^2>c\ph^{2t}\quad(t\ge10).
\]
The comparison starts with $86,139$ and propagates by addition. The choice of $c$ separates two close constraints. We need $c\ph^{10}>60$ to discard a partial overlap and $c\ph^{22}<139^2$ to include order eleven.

\paragraph{A single deletion retaining the two largest values.}
We adapt the first deletion in \cite[Section 4]{P4} to the present threshold. Suppose $r$ columns below $N$ occur in just $r$ additive rows, with absolute determinant $\Delta>0$ on these columns. We also allow an integral invertible row change among additive rows if the surviving rows are still additive up to sign. Delete these rows and columns. The remaining $t-r-1$ rows are independent. If $g$ is the gcd of the remaining values, the adjugate of the deleted block gives $g\mid\Delta z$ for each deleted value $z$. Primitivity gives $g\mid\Delta$. After division we have an admissible set containing at least two values and hence at least seven by \cite[Section 3]{P2}. Adjoining the sum of its largest two values preserves admissibility: their average lies strictly between them. The new set has order $t-r$. Thus by \cite[Theorem 1]{P2},
\begin{equation}\label{del}
 \frac{(M+N)^2}{\ph^{2t}}\le
 \frac{\Delta^2}{\ph^{2r}}\left(\frac{22}{\ph^7}\right)^2 .
\end{equation}
Indeed $L_j/\ph^j$ is bounded by $22/\ph^7$ from $j=6,7$ by the convex Fibonacci recurrence. The formula $13F_{j-5}+9F_{j-6}$ in that theorem agrees with $L_j$ by the same two initial values.

\begin{lem}\label{conn}
The graph is connected. Every connected subfamily containing $S$ satisfies $h_k>c\ph^{2k}$.
\end{lem}
\begin{proof}
Color rows by Gram component. Every row using just one top label meets $S$. A row using both must be $N+(M-N)-M$ and meets another representation of $M$ at $M$ alone. Hence all top users have the color of $S$. If there are several colors, some two must share a column, since otherwise nonsingularity gives square diagonal blocks and a block away from $S$ annihilates a positive vector.

Join different-colored rows sharing a column. Their overlap consists of a cancelling pair, necessarily below $N$. We apply only the initial, unmarked overlap classification in \cite[Section 2]{P2}. Its support hypotheses hold: $q$ additive rows need at least $q+1$ columns by independence and the positive kernel, and for $q=2,3,4$ at least $q+2$ by the no-doubling count there. The row $S$ is isolated in this overlap graph. Take one nontrivial component.
\begin{itemize}
\item A path of $r\ge2$ rows has $r$ shared columns used only there. On them the tridiagonal block has diagonal one after row signs and opposite off-diagonal products $-1$, so $\Delta=F_{r+1}$. For $f_r=F_{r+1}/\ph^r$, the recurrence $f_{r+2}=\ph^{-1}f_{r+1}+\ph^{-2}f_r$ and $f_3<f_4<f_2$ give $f_r^2\le4/\ph^4$. For $r\ge3$ the sharp bound is $25/\ph^8$, attained at four.
\item A star has three private central columns. Normalize the center to $(1,1,1)$ by column signs and orient the leaves as cyclic differences there. Their three outside columns are distinct by the support count for three rows. Replace one leaf by the sum of the three oriented leaves. The resulting row avoids all central columns and annihilates the positive outside values, so is additive up to sign. Delete the center and the other two leaves. The block has $r=3$, $\Delta=3$.
\end{itemize}
In both cases \eqref{del} gives $(M+N)^2/\ph^{2t}\le1936/\ph^{18}<0.335065<c$, impossible. This argument uses no subsequent reduction or bound on the number of marked colors. Finally extend any connected family containing $S$ to the full graph one adjacent row at a time. At size $j$ the inverse diagonal at the added row is at least $F_{2j-1}/F_{2j+1}>\ph^{-2}$ by \cite[Section 2]{P2}. Its reciprocal is the Gram determinant multiplier. The cost thus dominates the full cost, which is at least $(M+N)^2/\ph^{2t}>c$.
\end{proof}

\section{Local tests and two-dimensional projections}
For $t\ge10$ the successive integer minima for $k=4,\ldots,10$ are
\[
 23,\quad61,\quad158,\quad412,\quad1077,\quad2819,\quad7380 .
\]
For Gram matrix $G$ and a new long row with contact column $w$ the bordered determinant is
\[
 h'=3\det G-w^T\operatorname{adj}(G)w .
\]
We specify our finite tests throughout by the current rows and the following rule. For a contact test enumerate $w\in\{0,\pm1\}^k$ up to global sign. For a restriction test enumerate at most three nonzero entries $0,\pm1$ on the indicated columns, compute $w$ by inner products and discard magnitudes above one. On positive labels orient a sum with at most two positive entries and at most one negative. On signed labels allow all signs. When some contacts involve unspecified new columns, try all three products independently. Keep zero contacts separately. For nonzero contacts retain exactly $h'>c\ph^{2(k+1)}$. To compare exactly, $z=h'/c>1$ must satisfy
\[
 z^2-(F_{2k+1}+F_{2k+3})z+1>0 .
\]
Signs and fresh columns may still make a retained pattern impossible. A pair of old labels with prescribed relative sign determines the third by a sum or absolute difference, so distinct additive rows have inner product of magnitude at most one. We can prescribe independent additive rows and extend to a basis. When we choose a new basis we require the displayed additive rows to be independent and to include two representations of $M$. A positive Gram determinant including $S$ suffices. From then on we reorder only rows in that fixed basis until the next explicit choice. A connected extension can be tested immediately, since the rest can be added along a spanning tree.

\paragraph{Three consequences.}
A multiple contact has multiplier at most $5/2$, or $7/3$ if two targets are orthogonal, by projection onto their signed sum. Once such a multiplier fails it fails thereafter. If $5/2$ fails, all remaining extensions form trees attached by single edges.

\begin{lem}[Separation]\label{sep}
Let a connected prefix containing $S$ have cost less than $3c\ph^2/7$. Two orthogonal rows in the prefix cannot be joined by a path with all internal rows outside it. Two groups of outside rows meeting designated targets of the prefix stay in different components after removing the prefix, provided each group avoids the other's targets and every outside row meeting one of those targets belongs to its designated group.
\end{lem}
\begin{proof}
No subsequent row may touch an orthogonal pair. For the first assertion take a shortest such path and add its internal rows in order. The last touches the endpoint and the preceding row, which are orthogonal by minimality. For the second assertion take a shortest path between the two groups outside the prefix. Add its first row at a target and follow the path. Its last row meets its target and a predecessor avoiding that target. If the first row is in the prefix and is orthogonal to the other target, the first assertion applies directly to that row and the other target. When several outside rows are directly available, any one can be selected first. Only the two endpoints being separated must be orthogonal in the first assertion. In the second the targets need not be orthogonal.
\end{proof}

An additive basis restricted to any proper subset of columns has full column rank, since its kernel has full support and dimension one. Thus $k$ chosen rows including $S$ on $k+1$ columns require restriction rank at least two from the remaining rows if there are fresh columns. Also, if two summands occur together only in their defining row and otherwise always with opposite relative sign, their necessary second use is unique. For lower columns the two rows give $r=2,\Delta=2$ in \eqref{del}, impossible. This applies also after signing the two columns, since their block determinant is unchanged in absolute value.

Finally remove selected rows including $S$ and columns avoided by the remaining rows. In our applications two more columns than rows remain. Projection $\Pi$ onto the kernel preserves inner products with the value vector. For test vectors arranged as columns of $E$, their projected Gram matrix is
\[
 E^TE-\sum_C (C E)^T(CC^T)^{-1}(C E),
\]
where $C$ ranges over the remaining Gram components as row matrices. Thus three mutually orthogonal vectors with nonzero evaluations cannot meet disjoint groups of components. If two have positive evaluations and both projections are perpendicular to a third nonzero projection, their projected inner product must be positive.

\section{The first four rows}
We now prove Proposition~\ref{pred} for $t\ge10$. If $M\ge\ph^{t-1}/5^{1/4}$, then \cite{P3} gives $M=F_t$ and \cite{P4} gives $A_{t-1}$. Otherwise $9c\ph^2\sqrt5>25$ gives
\begin{equation}\label{ineq}
 5M<3T_t\le3(M+N),\qquad M>3d,\quad d=M-N.
\end{equation}

If $d$ is absent, $N$ cannot occur as a summand: its only possible result would be $M$. Its required two occurrences in the additive basis thus give two representations. With $S$ and two representations each of $M,N$, enumerate the $2$ by $2$ binary matrix of common summands across sums. Within a sum the two pairs are disjoint. Four overlaps would give $2M=2N$. One through three give $h_5\le60$, below the minimum 61. With no overlap $h_5=64$. Only single contacts to the four additive rows survive, each giving 164. Thus the top columns cannot recur. Each summand pair requires a contact by the two-column expansion. Joint multipliers are bounded by the product of individual multipliers, so $h_9\le64(164/64)^4<2819$.

Choose a basis with $D=N+d-M$, $X=x+y-M$ and $Y=u+v-N$. First prescribe $D,X$, which are independent, and extend to a basis. Since $X$ avoids $N$, both $x,y$ exceed $d$. Reuse of $N$ supplies $Y$ because $D$ is its only possible use as a summand. Prefer a representation of $N$ using $d$ if available. The Gram matrix in order $S,D,X,Y$ is
\[
 G=\begin{pmatrix}2&0&-1&-1\\0&3&1&h\\-1&1&3&j\\-1&h&j&3\end{pmatrix}.
\]
Using $d$ gives $h=j=0$, since sharing a summand would leave $2d$ in $X$. Otherwise $h=-1$ and $j=0,1$. These matrices are positive definite, so a preferred $Y$ can be prescribed even if it was outside the first basis. Fix the resulting basis until the choice of $Z$. At $j=1$ the determinant is 24 and no next contact reaches 61. We exclude $h=-1,j=0$ next.

\subsection{Exclusion of determinant 28}
The contact test allows a contact with $S$ only if orthogonal to $D$. Any further representation of $M,N$ avoids $d$ and meets $D$. Thus the top columns cannot recur. Contacts are required at $D,X,Y$ by reuse of $d$ and the two-column expansion. In these three coordinates the possibilities up to sign are
\[
\begin{array}{c|rrrrrr}
 &D&X&Y&A=(1,1,0)&B=(1,0,-1)&W=(1,1,-1)\\\hline
 h_5&72&71&71&67&67&64 .
\end{array}
\]
The first three denote unit contacts. Remove the four initial rows and top two columns when projecting. The test vectors $d,x+y,u+v$ have diagonal Gram matrix $\operatorname{diag}(1,2,2)$ and evaluate to $d,M,N$.

We explain the required contact for a pair of lower summands so far used only in their common row. If all later rows miss the sum, reuse requires the difference, with the third label fixed up to sign. Thus the two-column deletion just proved applies. In particular the six types displayed above must cover all three targets. We may select representatives in any order because each touches the original connected core. After deleting the core the retained rows are independent on $t-2$ columns and number $t-4$. The projected test matrix is therefore singular, and no diagonal vanishes because the three evaluations are positive.

We record a tree estimate. From $h_6=160$ or $h_7\le427$, $5/2$ fails. No parent can acquire three children. Adding three siblings together has multiplier $27(1-b)$, where $b\ge\ph^{-2}$ is the inverse diagonal at the parent by \cite[Section 2]{P2}. For both starting costs this multiplier divided by $\ph^6$ takes the cost below $c$. The root inverse diagonal in any resulting finite binary tree of long rows is $1/(3-\sum b_j)$ for child inverse diagonals $b_j$. Induction from $1/3$ gives a bound strictly below $1/2$, improved to $2/5$ with at most one child.

\paragraph{Units only.}
One of each type has 27 possible triples of mutual products. Only the orthogonal triple survives, giving 460. Thus any two different types are orthogonal. If a path between types exists outside the core, choose a shortest one over all different types. Its interior contains no core contact, as that would shorten the path. Take its endpoints and a representative of the third type as the triple. Since $460(7/3)<1077$, Lemma~\ref{sep} excludes that path. The three projections would be orthogonal.

\paragraph{A triple contact.}
After $W$ the next contacts are single at $D,X,Y,W$, giving respectively $164,160,160,164$. Select any further contact with the core first. After one such contact no other can touch the core, and $164(5/2)<412$. If this contact is at $Y$, the only next target is the new row. Every remaining row is orthogonal to $D,X,Y,W$. Here $W=d+x-u$ after exchanges. The coefficient of $d$ is zero, the two pairs have opposite coefficients within each pair, and those of $x,u$ agree. Support at most three forces all five to vanish. On the seven old columns only $D,X,Y,W$ and the extra contact can contribute additive rank, at most five instead of seven. Here $S$ is not an additive row and $t\ge10$ leaves other columns.

Otherwise the projected matrix is $\operatorname{diag}(l,m,2)-\alpha zz^T$ for $z=(1,1,-1)^T$, with $0<l\le1$, $0<m\le2$. If no other core contact occurs, only $W$ contributes, with $\alpha$ the positive inverse diagonal in its component. Otherwise the extra contact is orthogonal to $W$ and $164(5/2)<412$ prevents their branches from joining. It therefore subtracts from just one diagonal. Positivity of the projected diagonal entries gives $l,m>0$. Singularity forces $(1/l,1/m,-1/2)$ into the kernel. Evaluation gives $N=2d/l+2M/m>M$.

\paragraph{Two double types.}
$A,B$ together require mutual product zero and give 160. Only they can receive a next contact, giving 413, and a second child on the same root fails. Write $\alpha,\beta<2/5$ for their tree inverse diagonals. Subtract their two rank-one contributions from the test matrix. Eliminating the last two coordinates leaves
\[
 1-\frac{2\alpha}{2-\alpha}-\frac{2\beta}{2-\beta}>0,
\]
contradicting singularity.

\paragraph{One double type.}
Take $A$ or $B$ and the missing unit $R$. Only mutual product zero survives, giving 169. Next contacts are single, at $D$ (427), the other target of the double (421), the double itself (436) or $R$ (440). Select any extra core contact first. After 427 or 421 no other core contact is possible, and the double cannot have two children. In the absence of an extra core contact the double and $R$ separate by Lemma~\ref{sep}, since $169(7/3)<412$. With one extra contact all three roots are mutually orthogonal and $427(5/2)<1077$ keeps their trees disjoint. This also excludes a second copy of the double in either case, since such a copy would itself be an extra core contact of double type.

For $A$, the first two projections are perpendicular to the third but have negative inner product. For $B$, the first and third have singular block $\operatorname{diag}(l,m)-\alpha(1,-1)^T(1,-1)$. With no extra contact $(l,m)=(1,2)$, so $N=2d$, forbidden. Otherwise one entry is reduced by less than $1/2$ by the tree estimate. Then $\alpha=lm/(l+m)>2/5$, whereas the double has at most one child. This completes the exclusion.

\section{A positive difference}
We are left with $h_4=31$, $Y=d+a-N$, $M=2d+a$ and $a>d$ by \eqref{ineq}. An additional representation oriented positively at its result has contact column $(1,-1,-1,0)$ for $M$ or $(1,1,j,-1)$ for $N$, $j=0,-1$. A summand $a$ for $M$ would leave $2d$. The case $j=-1$ fails. The others give 64 and allow only single contacts away from $S$. Two distinct contacts with $X$ and the new representation are required, giving at most $161^2/64<412$. Hence no further top use is possible.

Write $b=a-d$. Let $R_n$ be the second largest distinct maximum at order $n$ as in \cite{P3}. The bounds below are all strictly less than the first row. Entries marked with a dash would leave fewer than seven values, excluded by \cite[Section 3]{P2} for the sizes in question. From orders 13 and 14 the comparisons propagate by addition, using $R_n=F_{n+1}+F_{n-10}$ for $n\ge10$.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
$t$&10&11&12&13&14\\\midrule
$T_t$&86&139&225&364&589\\
$4R_{t-3}$&80&132&212&356&580\\
$3L_{t-3}+L_{t-4}$&79&127&206&333&539\\
$6L_{t-4}$&--&132&210&342&552\\
$10L_{t-5}$&--&--&220&350&570\\
$16L_{t-6}$&--&--&--&352&560\\\bottomrule
\end{tabular}
\end{center}
In each deletion the retained additive rows vanish on the removed columns, are independent and number one less than the retained values. Divide by their gcd before applying an extremal bound.

\paragraph{Existence of $b$.}
If $d$ is not used again, delete $N,d$ and $D,Y$. The remaining gcd divides two since $M-a=2d$. Gcd one gives $M\le L_{t-3}$. For gcd two the nonstandard case gives the first strict upper bound on $M+N$ in the table by \cite{P3}. The standard case gives the second using $a\le2L_{t-4}$.

If $b$ is absent, choose a row $F$ reusing $d$, as just proved possible. It avoids $a$ because the only possible third values are $N$ and $b$, and $Y$ already accounts for $N$. Testing $d,a,x,y$ gives 70, with contacts $D,Y$. The restriction $d\pm(x-y)$ would make $N$ twice the smaller summand. A necessary contact $R$ at $X$ gives 176 at $X$ alone. The alternative 169 would meet $D$ but avoid $Y$, requiring $b$. In particular $R$ avoids $d,a$ since their coefficients are respectively the contact at $D$ and the difference of contacts at $Y,D$. No further row can meet both $D,Y$ by the test after 176. A row meeting $D$ alone among these two would again require $b$. Thus all later rows avoid $d$. The column $a$ has so far occurred only in $Y$ among the additive rows. Its required reuse now gives 442 at $Y$ or 424 at $Y,F$.
At 442 the only next targets are $D,F,R$ and the last row, with $D$ impossible. Since $442(7/3)<1077$, removing the four initial rows and two top columns separates $d,a,x+y$. At 424 the only next targets are $R$ and the last row. Here $424<427$ at the same size, so the binary tree estimate applies. The row $F$ cannot acquire any child and the last row has at most one child: two children on that row would give determinant 2760, below 2819. Eliminating descendants in the component of $F$ and the last row leaves diagonal entries 3 and greater than $5/2$, with off-diagonal $\pm1$. Subtracting the identity still leaves a positive definite matrix. Hence the projected block for $d,a$ is positive definite, impossible perpendicular to the projection of $x+y$.

\paragraph{Position of $b$.}
Since $b$ is now known to be present, prescribe $Z=d-a+b$. The positive determinants 76 and 81 below justify extending the five rows to a new basis (with $S$ appended). The exclusion of further top uses depends only on $S,D,X,Y$ and therefore still holds. All later selections are from this fixed basis. If $b=x$ then $y=3d$ and $h_5=76$. Restrictions reusing $d,a$ are $a$ alone (161), $a+b-y$ (196), $d-b+y$ (169). The first requires a next contact at $D$ alone, incompatible with orthogonality to $Y,Z$. The others give $a=2d$ or $N=2y$. With no reuse delete $M,N,d,a$ and $D,X,Y,Z$. The gcd divides three by $M=x+y=3d+b$ and primitivity. Write $g$ for this gcd. The two largest retained values have sum at least $x+y=M$. Their sum after division can be adjoined: their average is strictly between consecutive values, so doubling is still excluded, and the new row adds one to the rank. Hence $M\le gL_{t-4}$ and $N<M$. This gives $M+N<6L_{t-4}$, impossible. This deletion also works if $b$ is separate and $d,a$ do not recur.

\section{Two-column repetition}
Now $b$ is separate, $h_5=81$, in order $S,D,X,Y,Z$. We claim that subsequent rows avoid $d$ and use $a$ only with $b$ of matching sign. Test $d,a,x,y,b$. A violation using both $d,a$ would require $-d+a+b=0$, impossible. Other violations $F$ avoid contact with $X$. Take a required contact $R$ at $X$. The test allows $X$ alone or $D,X$ together. The latter would require opposite coefficients at $d,a$ and orthogonality to $Z$. Indeed the contacts at $D,Y,Z$ on coefficients $p,q,r$ at $d,a,b$ are $p,p+q,p-q+r$. Vanishing of the last two with $p\ne0$ would force $r=-2p$. Thus $R$ meets only $X$ and avoids $d,a,b$. Its contact of magnitude one at $X$ uses exactly one of $x,y$. The following table lists the next contact supports. The letters $F,R$ denote rows, and a grouped entry denotes simultaneous contacts.
\begin{center}
\begin{tabular}{rrll}
\toprule
$h_6$&$h_7$&Form of $F$&Next supports\\\midrule
170&426&$d$ and two fresh labels&$Z,R$\\
179&448&$d-b-z$&$D,X,Y,Z,F,R,DZ$\\
180&451&$a-f-g$&$D,X,Y,Z,F,R, DZ,XR,YF,ZF$\\\bottomrule
\end{tabular}
\end{center}
Fresh labels may be signed, changing both coordinate and value signs. In the first and last cases a difference $x-y$ instead of two fresh labels would violate orthogonality to $R$, which uses just one of $x,y$. In all three cases $451(7/3)<1077$ rules out future contacts to orthogonal pairs. At 426 all later rows avoid $d$ and are orthogonal to $F$. Its two fresh columns must be reused together, contrary to the two-column expansion.

\paragraph{The case 448.}
There is a borderline single contact at $X$. Its determinant is 1077, so the order-eight prefix test alone cannot discard it. With that row present, the largest next determinant is 2805, below 2819. For a multiple contact this follows from $1077(5/2)$, and for a single contact we test the eight diagonal cofactors. A next row is necessary since $t\ge10$. Thus only $R$ meets $X$ outside the original core.
A contact at $D$ avoiding $Y$ has $q=-p$ and $|2p+r|\le1$, hence $r=-p$. This is the already selected $Z$ up to sign. No simultaneous $D,Y$ is possible. Reuse of $a$ at $Y$ alone would require $a+b$, but orthogonality to $F$ forces that third value to equal $|d-b|$.

Start with signed coordinates $(u,v)=(b,z)$. Later coefficients $B,C$ on them give contacts $B,-B-C$ at $Z,F$. Thus the only nonzero restrictions up to sign are $u-v$ and $v$. Among the retained rows only $R$ meets $X$. It avoids $b$ as shown above, and orthogonality to $F=d-b-z$ forces it to avoid $z$ as well. The two types are orthogonal to $R$ and to each other across types. Indeed a cross contact would allow the second row to meet both the first row and a target orthogonal to it.

Remove $M,N,d,a$ and $S,D,X,Y,Z,F$. In the two-dimensional kernel the projections of $u,v$ are perpendicular to that of $x+y$ by separation. They are collinear and nonzero. Write $P$ for the orthogonal projection onto this kernel. Without the pair type, $P e_u=e_u$ would be orthogonal to $P e_v$, impossible. Without the single type, every retained row has restriction proportional to $(1,-1)$ on these two columns. Consequently $P(e_u+e_v)=e_u+e_v$. The projected Gram block is $I-\alpha(1,-1)^T(1,-1)$ and is singular by collinearity. Its eigenvalue on $(1,1)^T$ is one, so its kernel is spanned by $(1,-1)^T$. Thus $\|P(e_u-e_v)\|^2=0$. Pairing with the retained signed value vector, which lies in the kernel of the retained rows, gives $u=v$. This contradicts the distinct absolute values of the two labels.

The pair row must be $T=u-v-e$. A single row orthogonal to it must be $U=v-e-f$. The labels $e,f$ are fresh. The pair cannot touch $X$, nor can the last column of the single be $x,y$. The pair and single are chosen from the remaining rows, so neither can use any column deleted in an earlier step. Orthogonality to $R$ prevents use of its other labels. Each row is uniquely determined up to sign by its first two signed labels. Thus no other row uses $u,v$.

Replace $(u,v)$ by $(e,f)$ and the two targets by $T,U$. Contacts are now $-B,-B-C$ on the new coefficients. The targets are orthogonal, so simultaneous contact is forbidden. Deleting the two previous columns and these two rows preserves kernel dimension two, and the new labels $e,f$ again have distinct nonzero absolute values. For clarity, maintain the following invariant. Only $R$ meets $X$ among retained rows, and it avoids both current labels. Every earlier deleted column is zero on the retained rows. At the new step $R$ avoids $e$ by orthogonality to $T$, then $f$ by orthogonality to $U$. A new pair has one free slot, so meeting either $x$ or $y$ would contact $X$. A new single shares the free label of that pair to cancel their common coefficient product, leaving again just one slot. Neither can be $R$. All nonzero restrictions thus attach to one of two orthogonal targets, both orthogonal to $X$. Any path outside the enlarged prefix joining different target groups is excluded by Lemma~\ref{sep}; the cost cannot increase. In particular, after removing the selected rows the component containing $R$ contributes nothing to either current label. The same difference argument applies at every step. For the cost test the selected rows stay in the connected prefix. For projection they are removed. The argument repeats and would require indefinitely many fresh columns.

\paragraph{The case 451.}
Again $D,Y$ cannot be met together and a contact at $D$ without $Y$ repeats $Z$. Thus $d$ is excluded. A row reusing $a$ meets $Y$ and must avoid $Z$ by the support table. Its coefficient at $b$ therefore equals that at $a$, forcing result $a+b$. If this equals $|f|$ or $|g|$, the other absolute value is $b$ or $2a+b$, inconsistent with freshness or the upper order. Otherwise the row touches $Y,F$ and gives 1091. No later row can touch $F$ or $Z$. The two columns $f,g$ would have to be reused together with cancelling products, again impossible.

Delete the same four columns and six rows as at 448. The tests $b,f+g,x+y$ evaluate to $b,a,M$. Subsequent contacts with these vectors correspond to $Z,F,X$, respectively, with the sign reversed for $F$. Here $R$ belongs to the $X$ group. In the seven-row prefix take $\{X,R\}$ as one target set and $\{Z,F\}$ as the other. The support table forbids an outside row from meeting both sets. Lemma~\ref{sep} separates the two groups after prefix removal. Restoring $R$ for projection cannot connect them, since every outside neighbor of $R$ is in the first group. If no row meets both $Z,F$, all three separate. The only joint case has products $(1,-1)$ and determinant 1099. No further row can touch either. Its products with $b,f+g$ are both 1, so these projections have negative inner product. This contradicts collinearity and their positive evaluations.

\paragraph{Collision with a summand.}
By the deletion bound $6L_{t-4}$, $a$ must recur. Hence $a+b$ occurs. If it equals $x$ after exchange, the six rows give 185. The restrictions on $x,y,b$ are $x,y,x-y,x-y+b$. The last cannot coexist with $x-y$ by inner product two, and with either single gives 968. The two singles together give at most 1030. Restriction rank at least two forces a pair and a single, orthogonal, giving 1099 or 1150. They are
\[
 x-y-z,\qquad x+z-w\quad\text{or}\quad y-z-w .
\]
For clarity, the two possible pairs of rows have the same first row. Testing the old columns including $z,w$ leaves only $w$ and $z+w$ or $z-w$, respectively.

We give the induction also used for the collision in Section~\ref{last}. The selected prefix has one more column than rows. Only its final two labels $z,w$ are accessible to remaining rows. The last pair and single, denoted $P_0,Q_0$, have restrictions $-z$ and $\sigma z-w$, respectively, for $\sigma=\pm1$. They are orthogonal. The bound $1150(7/3)<2819$ excludes every subsequent contact with two orthogonal targets. At the later collision use $2879(7/3)<7380$ instead.

For coefficients $r,s$ on these labels the products are $-r,\sigma r-s$. If $r\ne0$ the second must vanish. Thus the only nonzero restrictions up to sign are $z+\sigma w$ and $w$. If there are unused columns both types are required by restriction rank. The pair has the form $P_1=z+\sigma w-e$. The single meets $Q_0$ and therefore cannot meet $P_1$, which is orthogonal to $Q_0$. To cancel the common product at $w$ it must be $Q_1=w+\sigma e-f$. Here $e,f$ are newly signed labels, distinct in absolute value, since all earlier labels except $z,w$ were inaccessible. Both rows are unique: the pair fixes $e$, and then the single fixes $f$. Hence no other row uses $z,w$. The restrictions of $P_1,Q_1$ on $e,f$ are again $-e,\sigma e-f$. Both rows attach to the prefix and the column surplus stays one. If no unused column remains, exactly one row is missing from the square matrix and it cannot fit on the two accessible labels. This finite descent excludes the collision.

\section{The last two stages}\label{last}
Write $u_0=a$, $u_1=b$, $u_2=d+2b$. The last is fresh by the preceding section. Use $S,D,X,Y$ and
\[
 T_1=a-d-b,\qquad T_j=u_{j-2}+u_{j-1}-u_j\quad(2\le j\le i).
\]
We need only $i=2$ and, if forced, $i=3$ with fresh $u_3=d+3b$. Put $k=i+4$, $U=u_{i-1}$ and $V=u_i$. The accessible old columns are $x,y,U,V$. We justify loss of access to $b$ before passing to $i=3$.

If $U$ does not recur, keep $x,y,V$ and all fresh columns, removing $k-1$ old columns and $k-1$ additive rows. The identities $M=3V-5U$ at $i=2$ and $M=8U-5V$ at $i=3$ show that the remaining gcd divides 5 or 8, respectively. Indeed it divides $M=x+y$ and $V$, and all deleted values are integral combinations of $U,V$ by reversal. Appending the largest pair sum after division gives $M+N<10L_{t-5}$ or $16L_{t-6}$, both excluded.

To make the enumeration exhaustive, order coordinates as $x,y,U,V$. A nonzero restriction uses one, two or three of them. Up to overall sign there are $4+6\cdot2+4\cdot4=32$ trials, including mixed signs with no positivity check. At each stage 18 survive the core test, of which eight use $U$. They are $U$, $x-y\pm U$, $U+V$, and $z\pm(U+V)$ for $z=x,y$. The all-positive triples cannot vanish. A completion of $U+V$ outside these columns must use a fresh result because earlier columns are inaccessible. This leaves the following uses of $U$, up to sign and exchange:
\[
 U,\qquad U\pm(x-y),\qquad U+V\ \text{with a fresh result or with result }x .
\]
A negative identification is impossible on positive labels. First suppose a row $B$ of either of the first two types occurs in the chosen basis, whether or not a continuation occurs too. A necessary row $R$ meeting $X$ must restrict to $x$ or $y$ alone and be orthogonal to $B$. Indeed all three possible $B$ restrictions give the same core products up to orientation since $x-y$ misses the core. For each, try every restriction touching $X$ and all three products with $B$. Only the two singles with product zero survive. A difference in $B$ would fill all three slots and give product of magnitude one with either single. This excludes the difference in $B$. Orient at $U$ and exchange to make $R$ use $x$.

\paragraph{Allowing simultaneous continuation.}
$V$ needs a second use. If a continuation occurs, take it as $C$, otherwise take any reuse of $V$. Test every restriction and all products against $B,R$. In each stage the test after $B,R$ leaves 13 restriction/product combinations: five on $x-y$, four on $x-y\pm V$, two on $V$ and two on $U+V$. The first five miss $V$. A difference $x-y$ together with $V$ would have nonzero product with $R$ where zero is required. Orient $C$ positively at $V$. Its product with $R$ is zero. The table lists the determinants for $\gamma=\langle B,C\rangle$.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
&After $B,R$&\multicolumn{2}{c}{$C$ on $V$ alone}&\multicolumn{2}{c}{$C$ on $U+V$}\\
$i$&&$\gamma=0$&$\gamma=-1$&$\gamma=0$&$\gamma=1$\\\midrule
2&1171&2982&2859&2988&2861\\
3&3056&7802&7474&\multicolumn{2}{c}{above $N$}\\\bottomrule
\end{tabular}
\end{center}
For $i=3$, $U+V=2d+5b>N$, and $M$ cannot recur. For the next test enumerate the same restrictions with all 27 products against $B,R,C$. A row with zero restriction or restriction $x-y$ misses all three test vectors $U,V,x+y$. Such rows are still retained in the projection and in every path considered for separation. In the single case there is no further contact with these vectors, since a continuation would have been selected first. In the continuation case the same sum cannot recur. At 2988 further $V$-only rows orthogonal to $B,R,C$ are allowed by the local test. Each can be taken first since it touches $T_i$. At 2861 none survive. The apparent $x-y\pm V$ restrictions require zero product with $R$ and are impossible.

Remove the first $k$ rows and the old columns except $x,y,U,V$. The remaining kernel has dimension two. For separation, first put $B,R,C$ into the connected prefix, retaining them in the matrix used for projection. Each touches the initial core, so their order is immaterial. At $\gamma=0$ the multiplier $7/3$ fails, separating $R,B,C$ and separating any extra $V$-only row from them. Indeed, append that extra row immediately after $B,R,C$ via $T_i$. Its three zero contacts now put it and each of $B,R,C$ under Lemma~\ref{sep}. A path through another one of these prefix rows is already excluded by taking consecutive visits to the prefix after core removal. Thus the projections of $U,V$ are perpendicular to that of $x+y$. Their inner product is zero in the single case and strictly negative in the continuation case, where only $C$ contributes to both. Each contradicts positivity.

At $\gamma=\pm1$ the multiplier $5/2$ fails. Only trees attach, so $R$ separates. Eliminate descendants of $B,C$ in their component, leaving
\[
 K=\begin{pmatrix}p&\gamma\\\gamma&q\end{pmatrix}>0 .
\]
For $\gamma=-1$ the inverse has positive off-diagonal entry, making the projected product negative. For $\gamma=1$ the restriction matrix on $U,V$ is $D_0=\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)$. Since $I-D_0^TK^{-1}D_0$ is positive semidefinite, so is $K-D_0D_0^T$, giving $p\ge1$. The projected product is $-(p-1)/(pq-1)\le0$, again impossible.

\paragraph{Forced continuation.}
We have excluded every $B$ in the chosen basis. Hence the only possible use of $U$ is a unique continuation. If fresh at $i=2$, it exhausts access to $b$ and gives the $i=3$ stage already excluded. If $x=u_3$, the seven rows occupy eight columns. Restrictions are $x,y,x-y,x-y+V$. The last requires $y=x+V=2d+5b>N$. The only pair of independent surviving restrictions is $x-y$ and $y$ with product zero, giving 2879. Testing their two fresh columns again leaves just a single and a pair. Since $2879(7/3)<7380$, the previous repetition applies. This proves Proposition~\ref{pred} for every $t\ge10$ and completes the proof of Theorem~\ref{main}.

\section{Finite checks and reproducibility}\label{finite}
The uniform argument uses the small-order counts of \cite{P3} and the fixed-size local tests. The following recalculations check the base cases and provide a separate search for counterexamples to Proposition~\ref{pred}. The induction does not use the terminal matrix counts. For orders 7 and 8 enumerate subsets downwards from each possible maximum through 22 and 35, respectively, excluding doubled pairs, then test gcd and all sum rows. Rank modulo 257 is exact since a minor of size at most eight has magnitude at most $3^4$. There are 25 and 443 sets. Keeping maxima at least $T_t$ gives the table and the first exception. Extending all 443 sets by one sum gives exactly the claimed high sets at order 9. Two extensions reaching 86 give just the lower construction and the standard example at order 10. The seed $A_{10}$ is accounted for independently by \cite{P4}.

For the supplementary search at orders 10 through 12, start with the three four-row patterns for $d$ present. If absent, use disjoint summand pairs or one or two matched overlaps. Nonmatching partial overlaps were excluded by the five-row test in Section 5. The code includes redundant matched cases. Both searches deliberately relax the prefix cutoff from $0.48786$ to $0.4878$ and keep the exact terminal threshold $T_t^2$. Add triples on increasing column indices in all signs up to reversal, fresh column signs and permutations. Require contact with the current family. The index of the first contacted row can be taken nondecreasing by choosing the least available such index at each step. Require room for two uses of every column in additive rows. In the first search, for each prefix collect all still possible old restrictions, including orthogonal rows, and require the column rank described in Section 4. Rank modulo $1000003$ is exact by the same minor bound. The second search omits the restriction-rank and column-coverage filters and checks every terminal determinant again by fraction-free elimination.

For current row matrix $A$ and $h=\det AA^T$, maintain
\[
 B=h(I-A^T(AA^T)^{-1}A),\qquad v=hA^T(AA^T)^{-1}e_1 .
\]
Pad new coordinates by diagonal $h$ and zero in $v$. For a new row $r$, put $w=Br^T$, $h'=rw$. The updates are $B'=(h'B-ww^T)/h$ and $v'=(h'v-w(rv))/h$. At termination normalize absolute coordinates of $v$ by their gcd, checking initial signs, top order, distinctness, doubling and the top sum.
\begin{center}
\begin{tabular}{rrrrrl}
\toprule
$t$&$T_t$&With filters&Without filters&Passing in each&Predecessors\\\midrule
10&86&100&132&0&none\\
11&139&260&308&8&$A_{10}$\\
12&225&528&672&0&none\\\bottomrule
\end{tabular}
\end{center}
The two filter columns count terminal matrices, before checking values. The searches share a connected-prefix enumeration and therefore test sensitivity to pruning. They do not give independent proofs. At each terminal matrix the second search verifies $h=(\det A)^2$ and $Av=he_1$. The supplementary program for the local tests uses rational inverses and the Berkowitz determinant to check the competing continuations in Section~\ref{last}. The additional order test reconstructs the Gram matrices of $B,R,C$ and checks all six permutations, including intermediate thresholds, for the six table cases and two formal continuations excluded by size at $i=3$. Searches along known extension paths through order 80 test only those paths.

\paragraph{Verification guide.}
The supplementary script \texttt{coverage.py} generates the 32 restrictions from scratch, repeats the tests after each choice of $B$, after $B,R$ and after $B,R,C$, and checks the collision at 2879. A restriction filling all three slots fixes its product with another row whenever the other row's coefficients on those slots are specified. Unspecified products are otherwise relaxed independently, so they can only enlarge the candidate list. The additional script \texttt{audit3.py} checks both signs of the collision induction, the numerical margins for separation, and the base inequalities used by the induction on the order. The test data use the row order displayed in each section. For example, after 448 the extra unit at $X$ borders a seven-row matrix. Its eight unit successors have determinants
\[
 2292,\quad 2628,\quad 2430,\quad 2700,\quad 2805,\quad 2742,\quad 2783,\quad 2783.
\]
To check such a list directly for a Gram matrix $G$, use $3\det G-\det G_{\widehat{j},\widehat{j}}$ for target $j$, with row and column $j$ deleted in the minor. This computation is invariant under changes of row signs.

\paragraph{Revision and verification materials.}
Version 2 corrects a sign in the case 448 of Section~7. When the single type is absent, the sum of the two coordinate vectors is fixed by the projection and their difference projects to zero. The theorem and proposition are unchanged. This version also gives a single-deletion proof of connectivity and details the collision induction and the last restriction tests. The verification package is version 2.0.0 of the \href{https://doi.org/10.5281/zenodo.25598195}{companion series}.

\paragraph{AI assistance and verification.}
OpenAI's ChatGPT generated the mathematical arguments, manuscript and checking programs under the author's direction. The computations are internal checks. The argument has not undergone independent review or formal verification.

\end{document}